\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=23.5cm,headheight=15pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{fancyhdr,xcolor,needspace}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,linktoc=all,
hyperfootnotes=false,pdfauthor={Ziming Wang},
pdftitle={Hyperbolic Strichartz estimates at each scale on the two-torus}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lam}{\Lambda}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ck}{\mathcal K}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries Hyperbolic Strichartz estimates at each scale\\on the two-torus}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.1cm}
\thispagestyle{plain}
\begingroup
\renewcommand*\thefootnote{}
\footnotetext{2020 \textit{Mathematics Subject Classification}. Primary 42B37.
Secondary 11J70, 28A80, 35Q41.\newline
\textit{Key words and phrases.} Strichartz estimates, decoupling, continued fractions, lattice points.}
\endgroup
\begin{abstract}
For every real nondegenerate indefinite binary quadratic form and every fixed $p>4$,
we determine the unit-time Strichartz norm on the two-torus up to constants
at each frequency cutoff. It suffices to test constant coefficients on the
whole box and on single arithmetic progressions. This determines the gain on irrational
tori asked for by Bourgain and Demeter \cite{BDH} in two dimensions for
these exponents. We use Du's subcritical parabola
decoupling theorem \cite{Du}. For rectangular tori we compute the Hausdorff and packing
dimensions of the joint level sets of the lower and upper growth exponents.
Every irrational slope admits common cutoffs attaining the scaling bound for
all $p\ge22/5$.
\end{abstract}
\begingroup
\small
\linespread{0.86}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $Q$ be a real indefinite quadratic form of rank two on $\R^2$.
For $N\ge2$ an integer, write $B_N=[-N,N]^2\cap\Z^2$ and let
$C_{p,Q}(N)$ be the norm from $\ell^2(B_N)$ to $L^p(\T^2\times[0,1])$ of
$$
 E_Q a(x,t)=\sum_{k\in B_N}a_k e(k\cdot x+tQ(k)),\quad
 e(y)=\exp(2\pi i y).
$$
Here $\T^2=\R^2/\Z^2$ has Haar measure of mass one and the coefficients
can be complex. The whole box gives the lower bound $N^{1-4/p}$ up to
a constant. A rational line in the zero set of $Q$ gives the competing
bound $N^{1/2-1/p}$. Their exponents agree at $p=6$.

In the discussion after their hyperbolic Strichartz corollary,
Bourgain and Demeter \cite{BDH} asked how much
one can gain on irrational tori when the line example is absent.
They also raised the question of removing the small power loss
above the crossing exponent. Ba\c{s}ako\u{g}lu and Wang
\cite[Theorem~1.4]{BW} removed it in that range.
For rectangular two-tori the estimate of Liu and Zheng
\cite[Theorem~1.1]{LZ} gives the sum of the two bounds for all $p\ge2$.
Liang, Shen and Wang \cite{LSW} established a fourth-moment dichotomy
for integral diagonal symbols. In the indefinite case the fourth norm
has order $N^{1/4}$ in the presence of a rational null line and
$(\log N)^{1/4}$ otherwise.

The arithmetic of an almost null line enters through its length
in the box and the time over which its phases stay close.
For $Q(m,n)=m^2-\theta n^2$ the problem sheet \cite[Section~3]{P355}
records the progression parameter \eqref{def} below and the answer
up to small powers for $2\le p\le4$, using decoupling into flat
pieces as in Guth, Maldague and Oh \cite{GMO}. It singles out
$4<p<6$ at cutoffs where this parameter is of intermediate size.
The sheet also reports a seminar announcement by B.~Liu on
irrationality measures. We could not determine its precise scope.

\subsection{Main results}
Write $Q(k)=(Tk)_1(Tk)_2$ with $T\in\mathrm{GL}_2(\R)$. Such a
factorization exists since the form has two distinct real null lines.
Write $s_p=1/2-1/p$, $d_p=1-4/p$ and define
\begin{equation}\label{def}
 \Lam_Q(N)=\max\left(1,\max_{v\in B_N\setminus\{0\}}
           \min\left(\frac{N}{|v|_\infty},\frac1{\sqrt{|Q(v)|}}\right)\right).
\end{equation}
We interpret the second entry as infinity if $Q(v)=0$.
\begin{theorem}\label{main}
For every $4<p<\infty$,
\begin{equation}\label{norm}
               C_{p,Q}(N)\sim N^{d_p}+\Lam_Q(N)^{s_p}.
\end{equation}
For $2\le p\le4$ and every $\eps>0$,
\begin{equation}\label{lowerp}
 \Lam_Q(N)^{s_p}\lesssim C_{p,Q}(N)
       \lesssim_\eps N^\eps\Lam_Q(N)^{s_p}.
\end{equation}
Both estimates are uniform for $T$ in a fixed compact subset
$\ck\subset\mathrm{GL}_2(\R)$. The constants may depend on $p$.
\end{theorem}

For $4<p<6$ one gains over $N^{s_p}$ at all large cutoffs
in the sense that $C_{p,Q}(N)=o(N^{s_p})$ precisely when there is no
rational null line. Indeed, any vector contributing at least
$cN$ to \eqref{def} has $|v|_\infty\le1/c$, so for fixed $Q$ this
can happen infinitely often only if one such vector is null.
The gain need not be a fixed power of $N$. When $p\ge6$, the box
term already dominates. At $p=\infty$ the norm is $2N+1$.

For $\alpha>0$ irrational, take $Q_\alpha(m,n)=m^2-\alpha^2 n^2$.
In particular the slope is $\sqrt\theta$ in the notation above.
Write $\alpha=[a_0;a_1,a_2,\ldots]$ and denote its convergents by
$p_j/q_j$. Let $D_0=1$ and $D_j=\max_{1\le i\le j}a_i$.
\begin{theorem}\label{cutoffs}
For $4<p<6$ set $v=4(p-4)/(6-p)$. Then
\begin{equation}\label{cutoff}
 \liminf_{N\to\infty}\frac{C_{p,Q_\alpha}(N)}{N^{d_p}}
 \sim_{\alpha,p}
 1+\left(\liminf_{j\to\infty}\frac{D_j}{q_j^v}\right)^{(6-p)/(4p)} .
\end{equation}
The two sides may both be infinite. At $N_j=\lceil q_j\sqrt{D_j}\rceil$
one has $C_{p,Q_\alpha}(N_j)\sim_{\alpha,p} N_j^{d_p}$
for every $p\ge22/5$.
\end{theorem}
We next describe the dependence of the oscillation on the slope.
Define
\begin{equation}\label{bw}
 b=\limsup_{j\to\infty}\frac{\log a_{j+1}}{\log q_j},
 \quad
 w=\liminf_{j\to\infty}
           \frac{\max_{1\le i\le j}\log a_i}{\log q_j}.
\end{equation}
Thus $2+b$ is the irrationality exponent. For fixed $\alpha$ let
$l_+(p),l_-(p)$ be the limsup and liminf, respectively, of
$\log C_{p,Q_\alpha}(N)/\log N$ as $N\to\infty$.

\begin{theorem}\label{profiles}
For every $2<p<\infty$,
\begin{equation}\label{profilesformula}
 l_+(p)=\max\left(d_p,s_p\frac{b}{2+b}\right),\quad
 l_-(p)=\max\left(d_p,s_p\frac{w}{2+w}\right).
\end{equation}
The set of subsequential limits is the whole interval
$[l_-(p),l_+(p)]$. Fractions of the form $\infty/(c+\infty)$
are interpreted as one.
\end{theorem}

\begin{theorem}\label{dims}
In every open subinterval of $(0,\infty)$ the possible pairs
in \eqref{bw} are precisely
\begin{equation}\label{admiss}
                  0\le b\le\infty,\quad 0\le w\le b/(1+b).
\end{equation}
For such a pair let $E(b,w)$ denote its exact level set in
that interval. Set $C=w/(1-w/b)$ if $0<b<\infty$, $C=0$ if
$b=0$, and $C=w$ if $b=\infty$. Then
\begin{equation}\label{dimsformula}
 \dim_{\rm H} E(b,w)=\frac{2-C}{2+b},\quad
 \dim_{\rm P} E(b,w)=1-\frac C2 .
\end{equation}
Here the Hausdorff dimension is zero for $b=\infty$.
\end{theorem}

Already at $p=4$ the two growth exponents recover both parameters.
Thus \eqref{dimsformula} describes the level sets of the entire
pair of functions in \eqref{profilesformula}. For instance at
$b=2$ the upper exponent for the fourth norm is $1/8$ and the
lower one ranges from $0$ to $1/16$. At these two extremes the
Hausdorff dimensions are $1/2$ and $1/4$, respectively.
In Section~\ref{exception} we deduce sharp dimension formulas for
the exceptional sets where no sequence of cutoffs attains the
scaling bound for $4<p<22/5$.

For comparison, the upper exponent for $4\le p<\infty$ already follows from Yang
\cite[Theorem~1.5]{Yang}. Indeed, adjoining two inactive variables
gives an indefinite form of rank two on $\R^4$ with normal directions
$(1,\pm\alpha,0,0)$. Integer vectors with a nonzero last pair have
distance at least one from these lines, so the exponent of the
normals in \cite[(1.12)]{Yang} is $2+b$. The four-dimensional
operator norm on product boxes is comparable to
$N^{2s_p}C_{p,Q_\alpha}(N)$ by Bernstein in the last two variables,
Parseval and Minkowski for the upper bound, and tensoring with
normalized Dirichlet kernels for the lower bound. A fixed change
in the time interval or cutoff does not affect the upper exponent.
This gives the first formula in \eqref{profilesformula}.
The proof below also determines the lower exponent and gives the
two-sided bound at individual cutoffs, including cutoffs at which
the progression length lies well below its upper power law.

\subsection{Organization}
Section~\ref{major} proves a bound for the largest values of $E_Q a$.
We retain a common primitive integral quadratic form at all the relevant times
and sum the divisors of its discriminant. In Section~\ref{trans} we prove a
bilinear bound. In addition to the two rulings familiar from the bilinear
decoupling of Demeter and Wu \cite{DW}, we exclude a shortest lattice
direction and its reflection. These two extra directions are exchanged
when we change the pairing in the fourth moment.

In Section~\ref{operator} we choose the subdivision parameter to be
a small fixed power of the original cutoff. At low values the bilinear
estimate can then afford a fixed power of this parameter. The other
terms require only a bounded number of applications of the subcritical
decoupling theorem of Du \cite{Du}, with no loss in scale. We treat
$p=6$ separately. Section~\ref{records} relates the norm to successive
record digits and proves Theorems~\ref{cutoffs} and~\ref{profiles}.
Section~\ref{dimension} proves Theorem~\ref{dims} and
Section~\ref{exception} computes the dimensions of the exceptional slope sets
and shows that prescribing the arithmetic lower limit in \eqref{cutoff}
at the critical level preserves both dimensions.
For related dimension problems see Fang, Moreira and Zhang \cite{FMZ}
on prescribed large digits and Cheng and Feng \cite{CF} on
individual digits with a prescribed normalization. Here the running
maximum in \eqref{bw} imposes a cumulative cost from earlier records.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $A\lesssim B$ means that $A\le C B$ with $C$ independent of
cutoffs, lattice parameters and coefficients. We allow dependence
on $\ck,p$ and indicate other dependences by subscripts.
We write $A\sim B$ for two-sided comparison, including compatible
infinite values in \eqref{cutoff}.
\item Lengths are Euclidean unless a different norm is indicated.
Angles are between unoriented lines. All logarithms are natural.
\item We use normalized Haar measure in the spatial variables.
Unless specified, the time interval has length one. Time translation
only multiplies the coefficients by phases, so all our norm bounds
hold on every translate of this interval.
\end{itemize}

\section{Large values for general binary forms}\label{major}

The high values will be estimated before each subdivision of the
frequency support. We give the argument for the full box, so it
remains uniform for arbitrary subsets. We use the major arc approach
of Killip and Vi\c{s}an \cite{KV} and Liu and Zheng \cite{LZ}.
The reduction to simultaneous approximation by slicing the kernel
is related to Yang \cite[Proposition~2.3]{Yang}. Here we allow
arbitrarily good simultaneous approximations.

\begin{proposition}\label{high}
For $4<p<\infty$ there is $\delta_0>0$ such that, for
$\|a\|_2=1$ and $F=E_Qa$,
\begin{equation}\label{largevalues}
             \int_{|F|>N^{1-\delta_0}} |F|^p\lesssim N^{p-4}.
\end{equation}
\end{proposition}

\subsection{A convolution estimate in time}
Fix $0<\eps<p-4$. Choose a large integer $m$ such that
$p_0=2m/(m-1)<2+\eps/2$. Let $\psi$ be nonnegative, smooth,
compactly supported and at least one on $[-2,2]$. For $R\ge1$,
$\rho>0$, let
$$
 \Phi_{R,\rho}(t)=
 \sum_{R\le r<2R}\sum_{\substack{a\in\Z\\(a,r)=1}}
                  \psi((t-a/r)/\rho).
$$
For $c,h>0$ with $(2R)^m h/c\le1$ we have
\begin{equation}\label{timetr}
 \left\|\int_0^1\Phi_{R,h/c}((t-s)/c)b(s)\dd s\right\|_{L^p_t[0,1]}
 \lesssim_\eps R^{(2+\eps)/p}h^{2/p}\max(1,c^{-1})^{2/p}
                         \|b\|_{L^{p'}[0,1]} .
\end{equation}

We first work on the circle with $\rho=h/c$. The fractions are
separated by at least $(2R)^{-2}$, giving a bounded $L^1$ to
$L^\infty$ norm. The Fourier coefficients of $\Phi_{R,\rho}$ satisfy
$$
 |\widehat\Phi_{R,\rho}(l)|\lesssim R\rho|\widehat\psi(\rho l)|D_{2R}(l),
$$
where $D_Y(l)$ counts the positive divisors of $l$ up to $Y$,
including every positive integer up to $Y$ for $l=0$.
Indeed, expanding the coprimality condition by M\"obius inversion
bounds the sum at denominator $r$ by $\sum_{b\mid r,\,b\mid l} b$.
There are at most $2R/b$ multiples of $b$ to consider.
For $Y\ge\rho^{-1}$ and $\xi>0$,
$$
 \sum_{|l|\le Y}D_{2R}(l)^m\lesssim_{\xi,m}Y R^\xi .
$$
To see this, group the $m$-tuples of divisors by their least
common multiple $b\le(2R)^m\le Y$. At most $\tau(b)^m$ tuples have
this least common multiple and there are at most $3Y/b$ multiples,
including zero. The divisor bound $\tau(b)\lesssim_\nu b^\nu$
with $\nu<\xi/m^2$ gives the estimate after summation.

By dyadic summation and rapid decay,
$\|\widehat\Phi_{R,\rho}\|_{\ell^m}\lesssim_{\xi,m}
R^{1+\xi}\rho^{1-1/m}$. Two applications of Hausdorff--Young
and H\"older now give the same bound for the convolution norm
from $L^{p_0'}$ to $L^{p_0}$, since $1/p_0'=1/m+1/p_0$.
Choose $\xi$ with $p_0(1+\xi)\le2+\eps$ and interpolate with
the $L^1$ to $L^\infty$ bound to obtain
$C_\eps R^{(2+\eps)/p}\rho^{2/p}$ on the circle.
For \eqref{timetr} rescale both variables in the bilinear pairing
by $c$. This costs $c^{2/p}$ after rescaling the two $L^{p'}$
norms. Partition $[0,1/c]$ into at most $\lceil1/c\rceil$ pieces
by integers, move each into $[0,1]$ and apply H\"older to each
sum of norms. The extra factor is at most $\lceil1/c\rceil^{2/p}$,
as required.

\subsection{One integral form for all the large arcs}
Write
$$
 Q_A(k)=A_1k_1^2+A_2k_1k_2+A_3k_2^2,\quad
 H_A=\begin{pmatrix}2A_1&A_2\\ A_2&2A_3\end{pmatrix},
 \quad Q=Q_A .
$$
We have $|A|\sim1$ and $|\det H_A|=(\det T)^2\sim1$.
Fix a real $\phi\in C_c^\infty(\R^2)$ equal to one on $[-1,1]^2$
and supported on $[-2,2]^2$. The kernel of the corresponding
smooth extension composed with its adjoint is
$$
 \mathcal K_N(x,t)=\sum_{k\in\Z^2}\phi(k/N)^2e(k\cdot x+tQ(k)).
$$
Choose $\kappa>0$ with $(6m+8)\kappa<1$. In the proof we may take
$N$ sufficiently large depending on the fixed parameters.
Consider times $|t|\le1$ with
$\|\mathcal K_N(\cdot,t)\|_\infty\ge N^{2-\kappa}$.

For each $w\in\{(1,0),(0,1),(1,1)\}$ split the sum into
$O(N)$ lattice lines parallel to $w$. Some line has a sum
of size $\gtrsim N^{1-\kappa}$. Its quadratic coefficient is
$tQ(w)$ and its linear coefficient is arbitrary. Choose a reduced
fraction $a/q$ with $q\le N$ and $|\beta|=|tQ(w)-a/q|\le1/(qN)$.
The line sum is bounded by
$$
                     C N q^{-1/2}(1+N^2|\beta|)^{-1/2}.
$$
Indeed, taking the origin on the line in the support, the scaled
amplitude is smooth on a fixed interval with uniform derivative bounds.
As in \cite[Lemma~2.2]{KV}, Poisson summation in residue classes
gives normalized quadratic sums of modulus at most $(2/q)^{1/2}$
by differencing. For the $O(1)$ dual points of $q^{-1}\Z$ within
$C(1+N^2|\beta|)/N$ of the linear coefficient use the second
derivative bound or the trivial estimate for the real integral.
For the remaining distances $z$ integration by parts gives
$O_M(N(Nz)^{-M})$. Summing this tail by the spacing $1/q$
gives the same bound after multiplication by the Gauss factor.

Hence in each direction $q\lesssim N^{2\kappa}$ and
$|\beta|\lesssim N^{-2+2\kappa}$. Subtracting the first two
coefficients from the third recovers $tA_2$. Taking a common
denominator, extracting the content of the numerator and reducing
the fraction, we obtain either $|t|\lesssim N^{-2+2\kappa}$ or
\begin{equation}\label{simult}
 \left|tA-\frac aq B\right|\lesssim N^{-2+2\kappa},\quad
 1\le q\lesssim N^{6\kappa},\quad (a,q)=1,\quad a\ne0,
\end{equation}
where $B\in\Z^3$ is primitive.
Here $D=|B|_\infty\lesssim q/|a|$ and
$\dist(B,\R A)\lesssim N^{-2+8\kappa}$. For two such vectors
at any two times, the cross product has size
$O(N^{-2+14\kappa})<1$. It is integral, so the vectors agree up
to sign. Thus for fixed $A,N$ one $B$ suffices for \emph{all}
times in \eqref{simult}. Choose its sign so that
$$
       B=c_*A+O(N^{-2+8\kappa}),\quad c_*\sim D,\quad
       \Delta=|\det H_B|\sim D^2 .
$$

\subsection{The kernel on an arc}
Let $c_1,c_2$ be the real parts of the eigenvalues of
$H_A^{-1}H_B$. Since this matrix is $c_*I+O(N^{-2+8\kappa})$,
both $c_i\sim D$, even when the eigenvalues are nonreal.
For a time in \eqref{simult} let $g=(q,\Delta)$ and
$\beta=\min_i |t-c_i a/q|$. Then
\begin{equation}\label{kernel}
 \beta\lesssim N^{-2+2\kappa},\quad
 \|\mathcal K_N(\cdot,t)\|_\infty
       \lesssim \frac{N^2\sqrt g}{q(1+N^2\beta)} .
\end{equation}
To prove this, first square the complete sums in the Poisson
formula and sum in one variable at fixed difference $z$.
Since $a$ is a unit modulo $q$, for every $\ell\in\Z^2$,
$$
 \left|q^{-2}\sum_{y\bmod q}e((aQ_B(y)+\ell\cdot y)/q)\right|^2
 \le q^{-2}\#\{z\bmod q:H_B z=0\bmod q\}\le 2g/q^2.
$$
The first Smith invariant of $H_B$ divides two by primitivity
and the second divides $\Delta$.

For $E=tH_A-(a/q)H_B$ let $s_1,s_2$ be the singular values.
They are $O(N^{-2+2\kappa})$, and
$s_1s_2=|\det E|\gtrsim\beta^2$ by the eigenvalue formula.
This gives the first bound in \eqref{kernel}.
For every $z\in\R^2$ the oscillatory integral
$$
 \int_{\R^2}\phi(y/N)^2 e(z\cdot y+y^\top E y/2)\dd y
$$
is bounded by $C N^2\prod_i(1+N^2s_i)^{-1/2}$.
Indeed, diagonalize the real symmetric matrix orthogonally,
insert smooth one-variable cutoffs on the scaled support and
use Fourier inversion of the remaining amplitude. Its Fourier
$L^1$ norm is uniformly bounded. The assertion then follows
from the two one-dimensional second derivative estimates.
The product bound is $O(N^2/(1+N^2\beta))$.

In the Poisson expansion $z=x-\ell/q$. Apart from one closest
point the distances are at least $1/(2q)$, and
$N/q\gtrsim N^{1-6\kappa}\gg N^{2\kappa}$.
Integration by parts gives a total for the other integrals of
$O_M(N^2(N/q)^{-M})$ for $M>2$. Combining with the complete sums
proves \eqref{kernel}. In the case of a zero numerator we use
$q=g=1$, $a=0$ and $\beta=|t|$ in the same proof.

\subsection{Summation and duality}
Partition the large times measurably according to the selected
approximations, resolving ties by any fixed ordering.
Group \eqref{simult} by the closest center index $i$, $g\mid\Delta$,
$r=q/g\in[R,2R)$ and $1+N^2\beta\in[H,2H)$ with $R,H$ dyadic.
Set $W=R\sqrt g H$. At each time the spatial $L^2$ convolution
norm is bounded by Plancherel. Interpolation with \eqref{kernel}
bounds the spatial $L^{p'}$ to $L^p$ norm by
$C N^{2-4/p} W^{-1+2/p}$.

The indicator of this group of times is bounded by the kernel
in \eqref{timetr} at the time difference, with $c=c_i/g$,
$h=H/N^2$, since $(a,r)=1$. We have
$\max(1,1/c)\lesssim\sqrt g$ by $g\le\Delta\lesssim D^2$.
Moreover $H\lesssim N^{2\kappa}$, $1/c\lesssim N^{6\kappa}$
and $R\lesssim N^{6\kappa}$, so $(2R)^m h/c\le1$.
Minkowski followed by \eqref{timetr} on the spatial norms gives
the space-time convolution bound
$$
 C N^{2-8/p} W^{-1+2/p} R^{(2+\eps)/p} H^{2/p}g^{1/p}
 \lesssim N^{2-8/p} W^{-\sigma},\quad
 \sigma=1-(4+\eps)/p>0 .
$$
Every nonempty group has $W\gtrsim\sqrt q\gtrsim\sqrt D$ and $W\ge RH$.
Thus $W^{-\sigma}\lesssim D^{-\sigma/4}(RH)^{-\sigma/2}$.
Since $\tau(\Delta)\lesssim_\sigma D^{\sigma/4}$, summing over $g$
and both dyadic indices gives $O(N^{2-8/p})$. For a zero numerator
only $H$ is summed and we use \eqref{timetr} with $R=c=1$.

To conclude, set $G=\one_{\{|F|>N^{1-\delta_0}\}}|F|^{p-2}F$
and $I=\langle F,G\rangle$. Cauchy--Schwarz in the coefficients
bounds $I^2$ by $\langle\mathcal K_N*G,G\rangle$, with $G$ extended
by zero in time. We have $\|G\|_{p'}=I^{1/p'}$ and
$\|G\|_1\le N^{-1+\delta_0}I$. Applying the last convolution
estimate at the large times and the kernel supremum elsewhere gives
$$
 I^2\lesssim N^{2-8/p}I^{2-2/p}+N^{2\delta_0-\kappa}I^2.
$$
Choose $0<2\delta_0<\kappa$ and absorb the last term for large
$N$. This proves Proposition~\ref{high}.\hfill$\square$

\section{A bilinear bound with four excluded directions}\label{trans}
Write $Q_0(x)=x_1x_2$, $B(h,d)=h_1d_2+h_2d_1$ and
$J(x_1,x_2)=(x_1,-x_2)$. Then $B(h,d)=0$ is equivalent to $h$
being parallel to $Jd$ for nonzero $h,d$. All angles below are
angles of unoriented lines. Let $\Gamma$ be any planar lattice
whose covolume is bounded above and below by positive constants.
Take a shortest vector of $\Gamma$, denote its length by
$\lambda$, and its unit direction by $e_0$. Set
$P=\max(1,\lambda^{-1})$. We have $\lambda\lesssim 1$ by the
area bound for lattices. The vector is primitive, and extending
it to a basis shows that consecutive lattice lines parallel to
$e_0$ are separated by $\operatorname{covol}(\Gamma)/\lambda
\sim P$. Points on each such line are spaced by
$\lambda\sim P^{-1}$.

For two finitely supported nonnegative functions $f,g$ on a
common translate of $\Gamma$ define
\begin{equation}\label{form}
 {\cal E}(f,g)=
 \sum_{\substack{a+b=c+d\\ |B(a-c,c-b)|\le1}}
               f(a)g(b)f(c)g(d).
\end{equation}
The expression inside the absolute value equals
$Q_0(a)+Q_0(b)-Q_0(c)-Q_0(d)$ under the linear constraint.
Let $\mathcal V$ consist of the two coordinate directions and
$e_0,Je_0$, allowing repetitions.

The next lemma keeps track of the cost of allowing the angle and
distance thresholds to shrink. A fixed power of $K$ is essential
because later $K$ will itself be a power of $N$.

\begin{lemma}\label{four}
Let $K\ge2$ be a sufficiently large integer and let $1\le L\lesssim N$.
Suppose that $f,g$ are supported in two cells of side $LK^{-10}$
in a common square of side $L$. Suppose that the difference $u$
of their centers has length at least $LK^{-5}$ and makes an
angle at least $K^{-4}$ with each member of $\mathcal V$.
Then for every $\eps>0$,
\begin{equation}\label{bil}
 {\cal E}(f,g)\lesssim_\eps K^{130} N^\eps\|f\|_2^2\|g\|_2^2.
\end{equation}
In particular the exponent of $K$ is independent of $\eps$
and the bound is uniform in the shortest vector length.
\end{lemma}

\begin{proof}
Each component of $u$ has modulus at least $cLK^{-9}$.
Apply the diagonal matrix
$$
 U=\operatorname{diag}\left(\sqrt{|u_2/u_1|},\sqrt{|u_1/u_2|}\right).
$$
It preserves $Q_0$, $B$ and the covolume and commutes with $J$.
In the new coordinates the components of the center difference
have common modulus $D_*=\sqrt{|u_1u_2|}\le L$.
The relative error in each component of any cross difference
is $O(K^{-1})$. Thus all cross differences have length comparable
to $D_*$ and make angles bounded below by an absolute constant
with both axes. Before applying $U$, the angular error was
$O(K^{-5})$. Since $\|U^{\pm1}\|\lesssim K^5$, the determinant
formula for the sine of an angle gives, after the change of coordinates,
a lower bound $cK^{-14}$ for the sines of the angles with $Ue_0,UJe_0$.

Let $P'$ denote the parameter $P$ of the new lattice.
If $P\le K^{20}$ then $P'\lesssim K^{25}$.
If $P>K^{20}$, the image of the old shortest vector has length
$O(K^5/P)$, whereas every nonparallel vector has length
$\gtrsim P/K^5$. Thus $Ue_0$ is still a shortest direction.
Only in the latter case do we need to track the angles with
the two lattice directions.

\smallskip
\noindent\textit{Subdivision and small differences.}
Choose $\delta=c_\eps K^{-16}/\log(2+N)$.
Partition each support in the new coordinates into
$O(\delta^{-2})$ subsets of diameter at most $c\delta D_*$
for a sufficiently small absolute $c$. For each frequency sum
$a+b$, group the pairs $(a,b)$ by the unit intervals
$[j,j+1)$ containing $Q_0(a)+Q_0(b)$. The sum of the squared
bin weights is bounded by \eqref{form}, and \eqref{form} is
bounded by three times that sum since only equal or adjacent bins
can meet. The triangle inequality in the space of bins followed
by Cauchy--Schwarz in both partitions gives a cost $O(\delta^{-4})$
in the normalized bound for \eqref{form}.

At each stage let $d_0$ be an actual cross difference of length $D$
and suppose the two supports each have diameter at most $\delta D$.
The angles of $d_0$ to the axes remain bounded below by a fixed positive
constant. For $P>K^{20}$ the angles to $Ue_0,UJe_0$ remain
$\gtrsim K^{-14}$. We justify the persistence of both conditions below.

Write $h=a-c=d-b$ in \eqref{form}. A fixed $h$ costs at most
$\|f\|_2^2\|g\|_2^2$ by Cauchy--Schwarz in the two translated
correlations. For $P\le K^{20}$ the number of vectors $|h|<2/\delta$
is bounded by
$$
       C(1+\delta^{-1}/P')(1+\delta^{-1}P')
       \lesssim K^{25}\delta^{-2}.
$$
For $P>K^{20}$ the representative is nonparallel to the shortest
direction, so $D\gtrsim P'$. If $h$ is parallel to that direction,
the angle of $c-b$ to $UJe_0$ and $|B(h,c-b)|\le1$ imply
$|h|\lesssim K^{14}/D$. This accounts for
$O(1+K^{14}P'/D)=O(K^{14})$ vectors including zero.
A nonparallel $h$ of length below $2/\delta$ forces $P'\lesssim1/\delta$.
Counting by parallel lines then gives $O(\delta^{-2})$ choices.
Thus for both cases the normalized cost of small differences is
$O(K^{25}\delta^{-2})$.

\smallskip
\noindent\textit{Changing the pairing.}
Take now a dyadic range $r\le |h|<2r$ with
$1/\delta\le r\le\delta D$. Since $|(c-b)-d_0|\le2\delta D$, the condition on $B$ gives
$$
       |B(h,d_0)|\lesssim1+\delta rD,\quad
       \dist(h,\R Jd_0)\lesssim\delta r .
$$
Write $w=Jd_0/D$. Since both coordinate directions are excluded,
$|B(w,w)|\gtrsim1$ and $|B(h,w)|\gtrsim r$.
Keep this range and this angular restriction on $h$.
For integer $j$ let $A_f(h,j)$ be the sum of $f(a)f(c)$ over
$a-c=h$ with $Q_0(a)-Q_0(c)\in[j,j+1)$. Define $A_g$ using
$(d,b)$ in place of $(a,c)$. The contribution to \eqref{form}
is at most $3\|A_f\|_2\|A_g\|_2$ by the same adjacent-bin estimate.

Partition the plane into strips parallel to $w$, of width
$\delta r/20$, then into squares of the same side within each
strip. Apply the triangle inequality in $\ell^2_{h,j}$ to
the strip containing $a$. The strip containing $c$ has only a
bounded number of possibilities relative to it. With the first
strip and $(h,j)$ fixed, two choices $a,a'$ obey
$$
 |B(h,a-a')|\le1,\quad |(a-a')\cdot w^\perp|\le\delta r/20 .
$$
The first follows by subtracting the two differences of $Q_0$.
It gives $|(a-a')\cdot w|\lesssim 1/r+\delta r\lesssim
\delta r$. There are therefore only $O(1)$ possible pairs
of squares containing $a,c$. The constant is independent of
$\delta$.

For a fixed pair of squares $I_1,I_2$, squaring the contribution
to the array norm gives a sum over $a-c=a'-c'$ with
$|Q_0(a)+Q_0(c')-Q_0(a')-Q_0(c)|\le1$. This is bounded by
\eqref{form} with inputs $f\one_{I_1},f\one_{I_2}$. Take for the
new representative difference one of the actual $h$ in this
contribution. Its length $D'$ is in $[r,2r)$ and the new diameters
are at most $\delta D'$. Write $K_r$ for the largest bound for
\eqref{form} at these children divided by the product of their
squared input norms, including children from the $g$ array.
Using the bounded multiplicity just proved, and denoting strips
by $S_i$, gives
$$
 \|A_f\|_2\lesssim K_r^{1/2}
       \sum_i \|f\one_{S_i}\|_2
           \left(\sum_{|j-i|\le C}\|f\one_{S_j}\|_2^2\right)^{1/2}
       \lesssim K_r^{1/2}\|f\|_2^2 .
$$
The same estimate holds for $g$.

At each step $D'\le2\delta D$ and the angle of the new direction
from the image under $J$ of the previous direction is $O(\delta)$.
The reflection $J$ permutes both the axes and the pair of lines in the directions
$Ue_0,UJe_0$. A branch of the recursion has $O(\log(2+N))$ steps
since the child length is at most $2\delta D$ and any child has length
at least $1/\delta$. Hence the cumulative angle error is
$O(c_\eps K^{-16})$, as required.
The normalized bound at a node is at most
$$
             C_*K^{25}\delta^{-2}+C_*\sum_{r\le\delta D} K_r .
$$
For fixed $\eps>0$, decrease $c_\eps$ further so that
$C_*(2\delta)^{\eps/2}/(1-2^{-\eps/2})\le1/2$. Induction from
the leaves gives a bound $2C_*K^{25}\delta^{-2}\max(1,D)^{\eps/2}$.
Multiplying by the initial subdivision cost gives at most
$C_\eps K^{25}\delta^{-6}N^{\eps/2}\lesssim_\eps K^{121}N^\eps$,
which proves \eqref{bil}.
\end{proof}

\section{The estimate on the torus}\label{operator}
\subsection{Changes of coordinates}
Consider any two partial sums of $E_Q$ and map their frequencies
to the plane by $T$, followed by an axis dilation
$\operatorname{diag}(v,1/v)$ with $v>0$ and a common translation.
Their new frequencies belong to a translate of a lattice as in
Section~\ref{trans}. In the new coordinates the original phase
$Q$ is $Q_0$ plus an affine function. Addition of two frequencies
is preserved in the sense that equality of two sums of two vectors
is unchanged. The affine part of the energy cancels on such an
equality. Majorizing the unit time interval by a nonnegative
Schwartz function with Fourier support in $[-1,1]$ and expanding,
we see that the squared $L^2$ norm of the product is bounded by a
constant times \eqref{form} for the moduli of the coefficients.

We use the following specific input from Du \cite[Theorem~1.1,
equations (1.1)--(1.2)]{Du}. For $0<\rho\le1/2$, let $g_i$ be a
finite family of Schwartz functions on $\R^2$ with Fourier supports in
$$
          |\xi-c_i|\le A\rho,\quad |\eta-\xi^2|\le B\rho^2
$$
for $\rho$-separated centers $c_i$ in $[0,1]$, with $A\ge1$ and
$B>0$ fixed. For $2\le p<6$ the inequality
\begin{equation}\label{du}
       \left\|\sum_i g_i\right\|_p
       \lesssim_{A,B,p} \left(\sum_i\|g_i\|_p^2\right)^{1/2}
\end{equation}
has a constant independent of $\rho$. We use only this strictly
subcritical assertion. In particular we will not apply \eqref{du}
at $p=6$.

We first derive an estimate for oblique strips.
Rescale an axis-parallel rectangle of side lengths $a,b$ in the
$T$ plane by reciprocal dilations to a square of side $L=\sqrt{ab}$.
Translate and divide both coordinates by $L$ to obtain a unit
square with coordinates $(u,w)$. Let $K$ be a large dyadic
integer and suppose $L\ge K^{10}$.
\begin{lemma}\label{narrow}
Fix $2\le p<6$.
Let $G$ be the part of $E_Q a$ corresponding to a set of
frequencies in
$$
             |w-c-du|\le C K^{-3},\quad
              K^{-1}/2\le |d|\le 1,\quad |c|\le C.
$$
There is a partition into disjoint subsets, each contained in
a square of side $C'/K$ in the unit coordinates, such that
the corresponding subsums satisfy
$$
     \|G\|_p\lesssim_{C,p}
           \left(\sum_i \sup_{s\in\R}
             \|G_i(\cdot,\cdot+s)\|_p^2\right)^{1/2}.
$$
\end{lemma}
\begin{proof}
In the normalized coordinates the phases are
$u X+wY+uwZ$ with $Z=L^2 t$, after a common spatial linear
change and a translation depending on time. The modulus is
spatially periodic for a common lattice. At each time its mean
over that lattice equals the original normalized spatial integral
for the same power. The same holds for every subsum.

For fixed $Y$, project to the frequency variables of $X,Z$ and
apply the linear map $(u,z)\mapsto (u,(z-cu)/d)$. Then
$$
                   |(uw-cu)/d-u^2|\le 2CK^{-2}.
$$
Group the frequencies by the $K$ intervals of equal length in $u$,
assigning each boundary point once. Their midpoints are $1/K$-separated.
The strip condition places each group in a square of side $C'/K$.

Multiply the sum by $\varphi((X,Y)/M)\chi(Z/L^2)$ with Schwartz
factors of compact Fourier support, $\varphi\ne0$, and $|\chi|\ge1$
on $[0,1]$. Such a $\chi$ is obtained by dilating and multiplying a
band-limited Schwartz function nonzero at the origin. For fixed $Y$
make the preceding linear change in frequency, with the dual change
$(X,Z)\mapsto(X+cZ,dZ)$ in physical space. Its Jacobian is the same
on both sides of \eqref{du}. The vertical error due to the cutoffs
is $O_C(K/M+K/L^2)$, at most $O_C(K^{-2})$ since $L\ge K^{10}$
and $M$ may be arbitrarily large. The horizontal error is $O(1/M)$.
Thus the whole group, after multiplication, satisfies the support
hypotheses of \eqref{du} with $\rho=1/K$ and fixed $A,B$.
No Fourier projection at an interval endpoint is needed.

Apply \eqref{du} and integrate in $Y$, using Minkowski since $p\ge2$.
Divide the $p$th powers by $M^2L^2$ and let $M\to\infty$.
At each time, integration over period cells gives convergence of the
weighted spatial means to the periodic means times $\int|\varphi|^p$.
The sums are finite, so the time integral passes to the limit by
dominated convergence. Restrict to $0\le Z\le L^2$ on the left.
On the right use the rapid decay of $\chi$ and the supremum over
intervals of length $L^2$ in $Z$. This gives the stated estimate.
\end{proof}

\subsection{A single line}
Suppose that the frequencies lie on an affine line in the original
integer box. For $2\le p<6$ we have
\begin{equation}\label{line}
                    \|E_Qa\|_p\lesssim_p\Lam_Q(N)^{s_p}\|a\|_2 .
\end{equation}
For $p=6$ we use the bound $C N^{1/3}\|a\|_2$, which follows by
interpolation of Parseval with the trivial supremum bound on a line.
Singletons require no argument. Otherwise translate the first point
to zero and write the frequencies as $jv$, $0\le j\le H\le2N/|v|_\infty$,
with $v$ a primitive integer vector. The translation only introduces
a modulation and a time-dependent spatial translation.
The coordinate $x\cdot v$ has uniform distribution modulo one.

Write $U_0=\max(1,|Q(v)|^{-1/2})$. When $H\le2U_0$ use Parseval and
the supremum to get the factor $(1+H)^{s_p}\lesssim\Lam_Q(N)^{s_p}$.
This includes $Q(v)=0$ and $|v|_\infty>N$. Otherwise let
$\rho=U_0/H<1/2$, so $U_0\le\Lam_Q(N)$.
In coordinates $X=H(x\cdot v)$ and $Z=H^2 Q(v)t$, the frequencies
are $(u,u^2)$, $u=j/H$. Split $[0,1]$ into $\lfloor1/\rho\rfloor$
equal intervals with disjoint endpoint conventions. Their midpoints
are separated by at least $\rho$ and no point lies farther than
$\rho$ from its midpoint.

Multiply by $\varphi_1(X/M)\chi(Z/(H^2 Q(v)))$ with $\varphi_1$
a nonzero Schwartz function of compact Fourier support and $\chi$
as above. Since $(H^2|Q(v)|)^{-1}\le\rho^2$, the thickened pieces
satisfy \eqref{du} for $M$ large. Apply that estimate and pass to
the spatial mean as in Lemma~\ref{narrow}, dividing the $p$th powers
by $M H^2|Q(v)|$. Each group has $O(U_0)$ frequencies and costs
at most $C U_0^{s_p}$ times its coefficient norm on every unit time
interval by the same interpolation. Their squared coefficient
norms add to $\|a\|_2^2$, giving \eqref{line}.

\subsection{A bounded number of subdivisions}
Fix $4\le p<6$. We also give the argument for $p=6$ after establishing
the estimates below six. Set
$$
 \mathcal A_p=
 \begin{cases}
 N^\nu\Lam_Q(N)^{1/4}, &p=4,\quad \nu>0,\\
 N^{d_p}+\Lam_Q(N)^{s_p},&4<p\le6 .
 \end{cases}
$$
For $4<p\le6$ use $\delta_0$ from Proposition~\ref{high} and choose
$\eps,\eta>0$ such that
$$
       10\eta<d_p,\quad \eps+250\eta<\delta_0(p-4).
$$
For $p=4$ instead take $10\eta<\nu$ and $\eps+250\eta<4\nu$.
Choose $K$ dyadic with $N^\eta\le K<2N^\eta$ and assume $N$
large enough that $K$ exceeds the fixed constants below.
Keep both $K$ and $N$ fixed throughout the recursion.

Let $M_p(L)$ be the supremum of $\|E_Qa\|_p$ for normalized
coefficients in $B_N$ whose support, after applying $T$, lies
in an axis-parallel rectangle of area at most $L^2$. Consider
$L\le C_1N$ where $C_1$ is large enough to include the whole
initial support. We can enlarge the rectangle to area $L^2$.
Apply the reciprocal dilations of Lemma~\ref{narrow} to the
rectangle. The resulting square has side $L$ and the transformed
lattice has covolume $|\det T|\sim1$.
If all frequencies are collinear use the preceding line bounds.
Otherwise the square meets two distinct lattice lines parallel
to a shortest vector, so $P\lesssim L$ in the notation of
Section~\ref{trans}. In particular $L\gtrsim1$ and the square
contains $O((1+L/P)(1+LP))=O(L^2)$ lattice points. For $L<K^{10}$
this gives the bound $O(K^{10})=O(\mathcal A_p)$ directly.

Suppose $L\ge K^{10}$. Divide the rescaled unit square into
cells of side $K^{-10}$. Let $F=E_Qa$ and write $F_i$ for the
sum over a cell with coefficient vector $a_i$. For $p>4$ discard
the region $|F|>N^{1-\delta_0}$ at cost $O(\mathcal A_p)$ in
norm by Proposition~\ref{high}. For $p=4$ work on the full domain.

Call a cell significant at a point with $F\ne0$ if
$|F_i|\ge K^{-30}|F|$ there. Consider first the points with
a significant pair satisfying Lemma~\ref{four} in the square
of side $L$. There $|F|^4\le K^{120}|F_i F_j|^2$ for at least
one such pair. On this part of the remaining domain we have
$$
 \int |F|^p
 \lesssim_\eps K^{250}N^{\eps+(1-\delta_0)(p-4)}
                \sum_{i,j}\|a_i\|_2^2\|a_j\|_2^2
 \lesssim\mathcal A_p^p ,
$$
where the exponent involving $\delta_0$ vanishes at four.
Indeed, the smoothed product estimate at the beginning of this
section and \eqref{bil} apply to every qualifying pair. The final
sum is at most one by disjointness.

In the remaining case every difference of significant centers
has distance at most $3K^{-4}$ from one of the four lines through
zero. The centers thus lie in four strips of this half-width
through any one of them. If no such strip contains five centers
of mutual distances at least $1/K$, maximal separated subsets
cover the significant centers by a bounded number of disks
of radius $1/K$. Otherwise take five such centers in one strip.
For any significant center $z$, two of the five have differences
from $z$ within $3K^{-4}$ of the same direction in $\mathcal V$.
Their mutual distance is at least $1/K$, so this direction makes
an angle $O(K^{-3})$ with the direction of the strip. Hence $z$
is within $O(K^{-3})$ of the central line of that strip. This
argument works even when two of the four directions are arbitrarily
close.

Use the following fixed partitions of the fine cells, assigning
each by its center. Use squares of side $1/K$, horizontal and
vertical strips of width $1/K$, and strips of width $K^{-3}$
parallel to each member of $\mathcal V$ at angle greater than
$1/K$ from both axes. A strip within $1/K$ of a coordinate
direction is covered by a bounded number of the corresponding
axis strips. In each case a bounded number of whole members of
a single partition cover all significant cells. The discarded
cells together cost at most $K^{-10}|F|$ at the point. It
follows that the narrow contribution to the norm is bounded by
an absolute constant times the sum, over the bounded number of
partitions, of the square sums of the block norms, each taken
to the power $1/2$. Indeed the pointwise maximum over bounded
selections is bounded by the full square function times a
constant, and $p\ge2$ allows Minkowski's inequality.

For the axis strips and coarse squares each member fits in a
rectangle of area at most $C L^2/K$ in the $T$ plane. For each oblique strip
use Lemma~\ref{narrow} when $p<6$, interchanging axes if necessary.
Each new piece lies in a rectangle of area $O(L^2/K^2)$ in the
$T$ plane. In each partition the squared coefficient norms add to one.
Consequently
\begin{equation}\label{rec}
   M_p(L)\le C_p\mathcal A_p+C_p M_p(C_0 L/\sqrt K)
\end{equation}
for $L\ge K^{10}$. Here $C_p$ may also depend on $\nu$ at four
and $C_0$ is independent of $K,N$. All estimates use complete
subsums, even when the original integral is restricted to low
values. At the next subdivision we normalize each new sum and
apply Proposition~\ref{high} anew when $p>4$.

Since $C_0/\sqrt K\le K^{-1/3}$ for $N$ sufficiently large,
the number of iterations starting from $C_1N$ is
$O(1+\log N/\log K)=O_\eta(1)$. This proves the upper estimates
for $4\le p<6$.
For $2\le p<4$ interpolation with Parseval gives \eqref{lowerp}
because the interpolation parameter is $4s_p$.

\subsection{The sixth norm and the lower bounds}
We now prove the sixth norm bound. Take $p=6$, choosing $\eps,\eta$ as above at this exponent.
The preceding argument only needs a replacement for the oblique
strip bound. Choose $4<q<6$ so close to six that
$(6-q)/2<\eta(q/2-1)$.
For any one oblique strip the sum $G$ satisfies
$$
 \|G\|_q\lesssim_q (N/K)^{s_q}\|a_G\|_2 ,
$$
where $a_G$ denotes its coefficients. Indeed Lemma~\ref{narrow}
at $q$ gives pieces of side $O(1/K)$ in the unit coordinates.
The original rectangle may be taken to have both sides $O(N)$,
since we can first intersect it with an axis-parallel square
of side $C_1N$ containing $T B_N$, then enlarge it inside that
square up to area $L^2$. Thus each piece has original diameter $O(N/K)$.
After an integer translation it lies in a box of radius
$N'\sim N/K$. We have already proved the upper bound at $q$
in such boxes, with $\Lam_Q(N')\le N'$ and $d_q\le s_q$.
The bound is uniform in time translates, and the squared
coefficient norms of the pieces add.

With the trivial estimate $\|G\|_\infty\lesssim N\|a_G\|_2$,
$$
 \|G\|_6^6\lesssim_q N^{6-q}(N/K)^{q/2-1}\|a_G\|_2^6
 \lesssim N^2\|a_G\|_2^6 .
$$
This is enough for the square sum over each fixed partition
of oblique strips. For the other partitions use the same
recursion as before. Hence \eqref{rec} holds also at six, with
$\mathcal A_6\sim N^{1/3}$. Interpolation with the supremum bound
now proves the upper estimate for $p>6$.

Constant normalized data on the full box give modulus
$\gtrsim N$ when $|x|\le c/N$ and $0\le t\le c/N^2$ for $c$
sufficiently small. This gives $N^{d_p}$. For $\Lam_Q(N)>1$
take a maximizing $v$ in \eqref{def} and $H=\lfloor\Lam_Q(N)\rfloor$.
Use constant normalized data on $jv$, $1\le j\le H$. The phases
stay in a fixed short arc for $0\le t\le c$ and $\|x\cdot v\|_{\R/\Z}\le c/H$.
This set has measure comparable to $1/H$ by Haar invariance.
The modulus on it is $\gtrsim\sqrt H$. This gives the other
term. A single frequency suffices when $\Lam_Q(N)=1$.
Theorem~\ref{main} follows.

\section{The records of continued fractions}\label{records}
\subsection{Growth exponents}
For $Q_\alpha$ abbreviate $\Lam_{Q_\alpha}$ by $\Lam_\alpha$.
Write $t_j=\log q_j$, $z_j=\log a_{j+1}$ and
$M_j=\max_{0\le i<j}z_i$ for $j\ge1$, with $M_0=0$. Then $t_{j+1}=t_j+z_j+O(1)$.
For $x=\log N$ the arithmetic function obeys
\begin{equation}\label{profile}
    \log\Lam_\alpha(N)=
       \max\left(0,\sup_{i\ge0}\min(x-t_i,z_i/2)\right)+O_\alpha(1).
\end{equation}
Indeed it suffices to consider primitive vectors $(m,n)$ with
nonnegative entries. If $|Q_\alpha(m,n)|$ is sufficiently small
in terms of $\alpha$, then $n\ne0$ and
$$
          |\alpha-m/n|<1/(2n^2).
$$
Thus $m/n$ is a convergent by Legendre's theorem. The usual
continued fraction bounds \cite{Khinchin} give
$$
     |\alpha-p_i/q_i|\sim(q_i q_{i+1})^{-1},\quad
     |Q_\alpha(p_i,q_i)|\sim_\alpha a_{i+1}^{-1}.
$$
Conversely a convergent whose larger coordinate exceeds $N$
has $x-t_i\le O_\alpha(1)$, so dropping it does not affect the
formula. These bounds also give the stated irrationality
exponent and $w\le b/(1+b)$, since $z_i/t_{i+1}$ has upper
limit $b/(1+b)$ and $t_j\ge t_{i+1}$ when $i<j$.

For $t_j\le x<t_{j+1}$ the main term in \eqref{profile} is
$$
                   \max\left(M_j/2,\min(x-t_j,z_j/2)\right).
$$
Earlier digits have reached their full contribution because
$t_{i+1}\ge t_i+z_i$. The maximum of
$\min(x-t_i,z_i/2)/x$ for fixed $i$ with $t_i>0$ occurs at
$x=t_i+z_i/2$. Earlier, fixed indices contribute $o(1)$ after
division by $x$. Thus the upper limit of the ratio in
\eqref{profile} is $b/(2+b)$.

If the minimum on the current interval equals $x-t_j$, the
ratio is at least $M_j/(2t_j+M_j)$. Otherwise it is at least
$M_{j+1}/(2t_{j+1})$. This gives the lower limit bound
$w/(2+w)$. In the opposite direction take $x=t_j+M_j/2$.
This need not lie in $[t_j,t_{j+1})$, but every term in
\eqref{profile} with $i\ge j$ is at most $x-t_j=M_j/2$,
and every earlier term is at most $M_j/2$. Taking a subsequence
on which $M_j/t_j$ tends to $w$ proves equality.
The main term in \eqref{profile} is Lipschitz with constant one,
so rounding $e^x$ to an integer is harmless. By Theorem~\ref{main}
the logarithmic norm exponent differs by $o(1)$ from the maximum
of $d_p$ and $s_p$ times this continuous ratio. Its successive
differences on integer cutoffs tend to zero. This proves
Theorem~\ref{profiles}, including the assertion on subsequences.

\subsection{Cutoffs with bounded loss}
For real $X\ge1$ define
$$
 F_\alpha(X)=\max\left(1,\sup_{i\ge0}
                     \min\left(X/q_i,\sqrt{a_{i+1}}\right)\right).
$$
Then \eqref{profile} gives $\Lam_\alpha(N)\sim_\alpha F_\alpha(N)$.
An equivalent formula is
\begin{equation}\label{minmax}
                F_\alpha(X)=\min_{j\ge0}\max\left(\sqrt{D_j}, X/q_j\right).
\end{equation}
Indeed the $j$th expression on the right bounds the terms with
$i<j$ by its first entry and the others by its second. Conversely
take the first $j$ with $X/q_j\le F_\alpha(X)$. Every earlier
$\sqrt{a_{i+1}}$ must be at most $F_\alpha(X)$, giving equality.

For $4<p<6$ write $r=d_p/s_p=2(p-4)/(p-2)\in(0,1)$ and
$v=2r/(1-r)$. For fixed $j$ the least value of
$X^{-r}\max(\sqrt{D_j},X/q_j)$ is
$(D_j/q_j^v)^{(1-r)/2}$, attained at $X=q_j\sqrt{D_j}$.
Rounding up changes the expression by a factor tending to one.
Every fixed finite collection of the terms in \eqref{minmax},
after division by $X^r$, tends to infinity as $X\to\infty$.
It follows that
$$
 \liminf_{N\to\infty} N^{-r}F_\alpha(N)
     =\liminf_{j\to\infty}(D_j/q_j^v)^{(1-r)/2}.
$$
Applying \eqref{norm} and using $(1-r)s_p/2=(6-p)/(4p)$ proves
\eqref{cutoff}.

In fact $D_j/q_j\to0$ for every irrational slope.
For $m<i\le j$ one has $a_i/q_j\le a_i/q_i\le1/q_m$.
The first $m$ terms contribute at most $D_m/q_j$, so we can
let $j$ and then $m$ tend to infinity. Thus at the cutoffs
in Theorem~\ref{cutoffs}, $\Lam_\alpha(N_j)\lesssim_\alpha
\sqrt{D_j}=o(N_j^{1/3})$. Since $d_p/s_p\ge1/3$ for
$p\ge22/5$, this proves the remaining assertion of that theorem.

\subsection{Intervals of cutoffs}
For every $T>0$ the set of real $X\ge1$ where
$F_\alpha(X)\le T X^r$ is exactly
\begin{equation}\label{intervals}
 [1,\infty)\cap\bigcup_{j\ge0}
 \left[(\sqrt{D_j}/T)^{1/r},(Tq_j)^{1/(1-r)}\right],
\end{equation}
with reversed intervals interpreted as empty. This follows from
\eqref{minmax}. By \eqref{norm} the corresponding upper level
constraint $C_{p,Q_\alpha}(N)\le C N^{d_p}$ for large fixed $C$
lies between the integer parts of two such unions, with constants
depending on $\alpha,p,C$.

In particular, there exist intervals of integer cutoffs $[A,B]$
on which $C_{p,Q_\alpha}(N)\lesssim_{\alpha,p}N^{d_p}$, with
both $A$ and $B/A$ tending to infinity, if and only if
$\liminf_j D_j/q_j^v=0$. For sufficiency use $T=1$ in
\eqref{intervals} and increase the left endpoint to the geometric
mean of the endpoints if necessary. In the converse direction
suppose that $D_j\ge c q_j^v$ eventually for some $c>0$.
Group the indices according to the common record $D=D_j$.
Within each group the left endpoint is $(\sqrt D/T)^{1/r}$ and
the rightmost endpoint is at most
$T^{1/(1-r)}(D/c)^{1/(v(1-r))}$. Their ratio is bounded since
$v(1-r)=2r$. At a new record $k$ the next left endpoint is
at least $c^{1/(2r)}q_k^{1/(1-r)}T^{-1/r}$, whereas the preceding
right endpoint is at most $(Tq_{k-1})^{1/(1-r)}$.
Their ratio tends to infinity because $q_k/q_{k-1}\ge a_k\to\infty$.
There are therefore arbitrarily long integer gaps between consecutive
groups, and no single group has unbounded endpoint ratio.

At the threshold $p=22/5$ we get entire intervals
$D_j^{3/2}\le N\le q_j^{3/2}$ on which
$C_{p,Q_\alpha}(N)\lesssim_\alpha N^{1/11}$.
The frequency of these cutoffs can be very low.
For example, suppose $w=1$ in \eqref{bw}. For $4<p<6$ and
large enough $C$ let
$$
 \mathcal S=\{N\ge2:C_{p,Q_\alpha}(N)\le C N^{d_p}\}.
$$
The lower and upper limits of
$(\log X)^{-1}\sum_{N\le X,\,N\in\mathcal S}1/N$ are respectively
$$
                  0,\quad\max\left(0,\frac{3r-1}{2r}\right).
$$
Indeed, let $k_i$ be the indices of strict records and
$L_i=\log q_{k_i}$. Since $\log D_j/\log q_j\to1$,
$$
 \log a_{k_i}=(1+o(1))L_i,\quad
 \log q_{k_{i+1}-1}=(1+o(1))L_i,\quad
 \log q_{k_i-1}=o(L_i).
$$
The last relation uses $q_{k_i}\ge a_{k_i}q_{k_i-1}$.
Hence $L_{i+1}/L_i\to\infty$.
For any fixed $T$ each record group in \eqref{intervals} gives
a single interval in logarithmic coordinates with endpoints
$(1/(2r)+o(1))L_i$ and $(1/(1-r)+o(1))L_i$.
Preceding groups have total logarithmic length $o(L_i)$.
The harmonic sum differs from logarithmic length by $O(1)$ per
nonempty interval. When $1/(2r)<1/(1-r)$ the largest limiting
ratio is reached at the right endpoints and the smallest just
before the next intervals. At equality each length is $o(L_i)$,
and in the reverse case only finitely many intervals are nonempty.
Applying both bounds for $\mathcal S$ from \eqref{intervals}
proves the formula. At $r=1/3$ the inner bound with $T=1$ still
gives intervals of unbounded endpoint ratio, and the outer bound
has intervening gaps with unbounded endpoint ratio. The upper and
lower natural densities are therefore one and zero at this threshold.

\section{Dimensions of the joint level sets}\label{dimension}
We use the characterization of packing dimension by countable
covers and upper box dimension \cite{Falconer}. All logarithms
are natural. For a prefix of length $n$ with fixed integer part,
its continued fraction cylinder has length
$1/(q_n(q_n+q_{n-1}))$. Conditional on this prefix, the Lebesgue
probability that the next digit is at least $A\ge1$ is at most
$2/A$, by the usual fractional linear parametrization of the
cylinder.

\subsection{The upper bounds}
We work with a fixed integer part. For each $\eta>0$ we will
cover $E(b,w)$ by countably many sets such that in each set
the number of prefixes ending at some denominator in $[Q,2Q)$
is at most
\begin{equation}\label{cost}
                       O_\eta(Q^{2-C+\eta})
\end{equation}
for large dyadic $Q$, with constants allowed to depend on
the set. When $w=0$ use the cylinder lengths and the fact that
the depth is at most $O(\log Q)$ by Fibonacci growth.

Suppose $w>0$. Choose $0<c<w$ and, for finite $b$, choose
$B>b$. By taking a countable union we may assume that
$M_n\ge c t_n$ and $z_n\le B t_n$ for all $n$ beyond a fixed
index, and that the prefix up to this index is fixed.
For $b=\infty$ omit the second condition. Fix an integer $k$,
taking $k=1$ if $b=\infty$. If $q_n\in[Q,2Q)$ and $Q$ is
large enough, there are indices
$n>i_1>\cdots>i_k$ such that
$$
                 z_{i_j}\ge c(c/B)^{j-1}\log Q .
$$
Indeed choose $i_1$ at a maximum among the first $n$ digits.
Then $t_{i_1}\ge z_{i_1}/B$, so the same argument applies
with $i_1$ in place of $n$. At each of the finitely many steps
the chosen digit must be beyond the fixed initial prefix for
$Q$ large. For $k=1$ the threshold is just $c\log Q$.

For a given tuple of indices, successively applying the
conditional tail bound to the digits in increasing order
bounds the total length of the corresponding depth $n$
cylinders by
$$
                      2^k Q^{-c\sum_{j=0}^{k-1}(c/B)^j}.
$$
There are $O_k((1+\log Q)^{k+1})$ choices including $n$.
Each cylinder with denominator in $[Q,2Q)$ has length
$\gtrsim Q^{-2}$. Choose $c$ close to $w$, then $B$ close to
$b$ and $k$ large if $b<\infty$. This proves \eqref{cost}.

For $0<b'<b$, infinitely often the next digit exceeds $q_n^{b'}$.
For every corresponding prefix we need only an interval of
length $O(Q^{-2-b'})$ about its convergent. Summing Hausdorff
costs over dyadic $Q$, then letting $\eta\downarrow0$ and
$b'\uparrow b$, gives the Hausdorff upper bound, including
$b=\infty$. For $b=0$ the bound is automatic.

At resolution $X^{-2}$ choose the prefix with
$q_n\le X<q_{n+1}$. The distance to its convergent is at most
$1/(q_n X)$, so $O(X/Q)$ intervals suffice for this prefix.
Summing \eqref{cost} times $X/Q$ up to $Q\le X$ costs
$O_\eta(X^{2-C+\eta})$, since $C\le1$. Bounded denominators cost
$O(X)$. The upper box dimension of each member of the countable
cover is at most $1-C/2+\eta/2$. This proves the packing
upper bound.

\subsection{A construction with two types of steps}
For $b=0$ the set with $w=0$ has full Lebesgue measure by the
digit tail bound, the exponential lower bound on $q_n$ and
Borel--Cantelli. Take $0<b\le\infty$ and $w$ as in
\eqref{admiss}. Start with a cylinder inside the prescribed
open interval. We specify target logarithmic denominators $T_j$
just before a large digit and target logarithms $B_j$ for that
digit. Starting with $T_1$ sufficiently large, use
$$
 B_j=\begin{cases}bT_j,& b<\infty,\\ jT_j,& b=\infty,\end{cases}
 \quad
 T_{j+1}=\begin{cases}
 B_j/w+\sqrt{T_j},&w>0,\ b<\infty,\\
 B_j/w+T_j+\sqrt{T_j},& w>0,\ b=\infty,\\
 (j+1)(T_j+B_j),&w=0 .
 \end{cases}
$$
In all cases the gap after the digit is at least $\sqrt{T_j}$.
Writing $S_j=\sum_{i<j} B_i$, we have
\begin{equation}\label{budget}
            B_{j-1}/T_j\longrightarrow w,\quad S_j/T_j\longrightarrow C .
\end{equation}
Indeed $T_{j-1}/T_j$ tends to $w/b$ for finite $b$ and to zero
for infinite $b$. Apply the contraction
$S_j/T_j=B_{j-1}/T_j+(T_{j-1}/T_j)(S_{j-1}/T_{j-1})$.

For the free part of stage $j$ take $U_j=\exp(T_{j-1}^{1/3})$,
with a fixed sufficiently large value at the first stage.
There is a collection of $\gtrsim U_j^2/\log U_j$ finite
words of equal length whose continued fractions with integer
part zero have denominators in $[U_j,2U_j]$. Indeed the number
of reduced fractions in $(0,1)$ with denominators in this
range is $\gtrsim U_j^2$ by the elementary coprime pair count.
One may count pairs by M\"obius inversion, using
$\sum_{n\ge1}\mu(n)n^{-2}=1/\zeta(2)>0$ and an
$O(U_j\log U_j)$ error. Taking the expansions with last digit
at least two gives lengths $O(\log U_j)$, so one length suffices.

Append independent uniform words of this collection until the
logarithm of the denominator first reaches $T_j$ at a word
boundary. Then append one digit chosen uniformly among the
integers in $[e^{B_j},2e^{B_j}]$. This specifies a probability
measure on infinite paths and hence on irrational numbers.
Each free word increases the logarithm of the denominator by
$\log U_j+O(1)$, by the continuant product inequalities
$q q'\le q_{\rm concat}\le2q q'$. The overshoot is
$O(1+\log U_j)$, much less than the gap to the next free target.
Before and after the large digit the logarithmic denominators
are therefore
\begin{equation}\label{sizes}
            T_j+O(1+\log U_j),\quad
            T_j+B_j+O(1+\log U_j)
\end{equation}
uniformly. Stopping at a word boundary depends only on the
prefix read so far. Distinct stopping prefixes at any one step
are incomparable under extension and their cylinders have
disjoint interiors.

Each free digit has logarithm at most $\log(2U_j)$, negligible
relative to the logarithm of the entering denominator as
$j\to\infty$. In fact this is $o(B_{j-1})$. The large digits
eventually form successive records. Between records the ratio
defining $w$ is smallest immediately before the next large digit.
Thus \eqref{budget} and \eqref{sizes} give exactly \eqref{bw} on
every path.

\subsection{Mass estimates}
The negative log probability of a free word is at least
$2\log U_j-O(\log\log U_j)$, and that of a prescribed large
digit is $B_j+O(1)$. Consequently the negative log masses
of the cylinders just before and just after the large digit
are at least
\begin{equation}\label{cyl}
             2T_j-S_j-o(T_j),\quad
             2T_j-S_j+B_j-o(T_j),
\end{equation}
respectively. All errors are uniform over paths. Indeed, beyond
any sufficiently late fixed stage the cost per free word is
at least $2-\eta$ times the log denominator increment.
The total free increment before the jump is
$T_j-S_j+O(j+\log U_j)$, and $\eta$ is arbitrary.

At radius $e^{-2T_j}$ an interval meets at most $e^{o(T_j)}$
of the cylinders just before the jump, since each has length
at least $e^{-2T_j-o(T_j)}$. It follows that each subset of
positive outer measure for the constructed probability has upper
box dimension at least $1-C/2$. Every countable cover has such
a member. This proves the packing lower bound even when $b=\infty$.
In that case nonemptiness suffices for the Hausdorff lower bound.

For finite $b$, consider an arbitrary interval of radius
$e^{-2x}$. If $T_j\le x\le T_j+B_j$, use both families of
cylinders in \eqref{cyl}. The second family has lengths at least
$e^{-2(T_j+B_j)-o(T_j)}$, and therefore the negative log mass
of the interval is at least
$$
        2T_j-S_j+\max(0,2(x-T_j)-B_j)-o(T_j).
$$
After division by $2x$, the main expression is smallest at
$x=T_j+B_j/2$, where it tends to $(2-C)/(2+b)$.
If $T_j+B_j\le x\le T_{j+1}$, stop each path after the jump or
at the first subsequent word boundary with log denominator at
least $x$, whichever first satisfies this threshold. Here
$\log q=x+o(x)$ uniformly. The argument for \eqref{cyl} gives
negative log masses at least $2x-S_{j+1}-o(x)$. The cylinders
are disjoint up to endpoints, again with a loss of at most
$e^{o(x)}$ in passing to the interval. The ratio
$1-S_{j+1}/(2x)$ is increasing, and its left endpoint was
covered by the preceding estimate. The mass distribution
principle proves the Hausdorff lower bound, completing
Theorem~\ref{dims}.

\section{Cutoffs attaining the scaling bound}\label{exception}
We return to $Q_\alpha$ with positive irrational $\alpha$.
The two growth exponents distinguish oscillation on a power
scale from a uniform gain. We first give the size of the set
on which a prescribed oscillation occurs.

\begin{corollary}\label{osc}
Let $2<p<6$, $d=\max(0,d_p)$, and $0<r\le s_p-d$. On every
open interval of positive slopes the sets where $l_+(p)-l_-(p)$
equals $r$ and where it is at least $r$ both have Hausdorff
dimension $1-(d+r)/s_p$ and packing dimension one.
\end{corollary}
\begin{proof}
By \eqref{profilesformula} either condition implies
$b\ge b_0=2(d+r)/(s_p-d-r)$, taking $b_0=\infty$ for a zero
denominator. The cover by convergents in Section~\ref{dimension}
with the trivial prefix count gives Hausdorff dimension at most
$2/(2+b_0)$. Both bounds are attained by $E(b_0,0)$.
\end{proof}

\subsection{An exceptional set of slopes}
For $4<p<6$ define
$$
 Z_p=\left\{\alpha>0\ \text{irrational}:
      \liminf_{N\to\infty} N^{-d_p} C_{p,Q_\alpha}(N)=\infty
       \right\}.
$$
\begin{theorem}\label{exceptthm}
For $4<p<22/5$ let $v=4(p-4)/(6-p)$. In every positive open interval,
$$
 \dim_{\rm H} Z_p=
 \begin{cases}
     (2-v)^2/(2+v)^2,&0<v\le2/3,\\
     (1-v)/(2-v),&2/3\le v<1,
 \end{cases}
 \quad
 \dim_{\rm P} Z_p=1-v/2 .
$$
For $22/5\le p<6$ the set is empty.
\end{theorem}
\begin{proof}
For $22/5\le p<6$, the cutoffs of Theorem~\ref{cutoffs} give the last assertion.
When $0<v<1$, use the definition of $w$ in \eqref{cutoff} to obtain
$$
              \{w>v\}\subset Z_p\subset\{w\ge v\}.
$$
The prefix count with any $c<v$ and $k=1$ in
Section~\ref{dimension} gives packing dimension at most
$1-c/2$ for $\{w\ge v\}$. The reverse bound in the limit follows
by taking $E(\infty,w')$ and $w'\downarrow v$.

For the Hausdorff upper bound define
$$
        f_v(b)=\frac{2-vb/(b-v)}{2+b},
                \quad b\ge v/(1-v).
$$
The union over $b$ is uncountable, so the upper estimate requires
a countable cover. Cover the finite admissible values by rational
open intervals $(b',B)$ with $v<b'<B$. On each interval use
$M_n\ge c t_n$ eventually, $z_n\le B t_n$ eventually, and
$z_n>b't_n$ infinitely often. The prefix proof gives dimension
at most $(2-cB/(B-c))/(2+b')$. Let $c$ tend to $v$.
For each $\eta>0$ use just the countable subcollection of
intervals for which the resulting bound is at most
$\sup f_v+\eta$. These still cover every finite admissible value
by continuity. The slopes with $b=\infty$ have Hausdorff
dimension zero. Conversely for each $v<w'<1$, Theorem~\ref{dims}
gives the lower bound $\sup f_{w'}$ using the corresponding
level sets. The sign of the derivative of $f_v$ is the sign of $4v-(2-v)b$.
Thus the maximum occurs at $b=4v/(2-v)$
if $v\le2/3$ and at the left endpoint otherwise. Evaluating
and using continuity as $w'\downarrow v$ proves the formulas.
\end{proof}

\subsection{Refining the critical level}
The exponent $w$ alone need not decide whether \eqref{cutoff}
is finite. We can prescribe the arithmetic lower limit itself
without decreasing either dimension.

\begin{theorem}\label{critical}
Let $0<v<1$ and $v/(1-v)\le b\le\infty$. For every
$c\in[0,\infty]$, the subset
$$
 \left\{\alpha\in E(b,v):
      \liminf_{n\to\infty}\frac{D_n}{q_n^v}=c\right\}
$$
has the same Hausdorff and packing dimensions as $E(b,v)$.
\end{theorem}

\begin{proof}
We modify the construction in Section~\ref{dimension}, retaining
the notation $S_j,U_j$ and taking $w=v$. Replace the target
sequences by
$$
 B_j=\begin{cases}
 bT_j+T_j^{3/4},&b<\infty,\\
 (j+2v/(1-v))T_j,&b=\infty,
 \end{cases}
 \quad T_{j+1}=\frac{B_j-\chi_j}{v},\quad
 \chi_j=\begin{cases}
 -\sqrt{T_j},&c=0,\\
 \log c,&0<c<\infty,\\
 \sqrt{T_j},&c=\infty .
 \end{cases}
$$
For finite $b$, $b(1/v-1)\ge1$. The extra term $T_j^{3/4}$
ensures that $(T_{j+1}-T_j-B_j)/\sqrt{T_{j+1}}$ tends to infinity
even in the equality case. When $b=\infty$ the offset gives
$T_{j+1}-T_j-B_j=(1+j(1/v-1))T_j-\chi_j/v$.
Thus the gap exceeds $\sqrt{T_{j+1}}$ from the first step for
sufficiently large $T_1$, and the ratio tends to infinity.
The limits in \eqref{budget} are unchanged.

Stop the free words at the first word boundary where the logarithm
of the denominator reaches $T_j-\sqrt{T_j}$. Write $q$ for this
denominator and $q'$ for its predecessor. We have
$T_j-\log q=\sqrt{T_j}+O(1+\log U_j)$ and $\log U_j=o(\sqrt{T_j})$.
Append the single digit
$$
                 a=\left\lfloor\frac{\exp(T_j)-q'}q\right\rfloor.
$$
For large initial $T_1$ this is a positive integer. The new
denominator $aq+q'$ lies in $(\exp(T_j)-q,\exp(T_j)]$ and has
logarithm $T_j+o(1)$ uniformly. Choose the next digit uniformly
among the integers of $[\exp(B_j),(1+1/j)\exp(B_j)]$.
Its logarithm is $B_j+o(1)$.

Eventually only the designated large digits set records.
Indeed each free digit has logarithm at most $\log(2U_j)$
and the inserted digit has logarithm $O(\sqrt{T_j})$,
both $o(B_{j-1})$. Between two records the smallest quotient
$D_n/q_n^v$ occurs immediately before the second. Its logarithm
is $B_{j-1}-vT_j+o(1)=\chi_{j-1}+o(1)$.
This proves the assertion about $c$, and the digit and denominator
limits still give $(b,w)=(b,v)$.

The inserted digits consume a total logarithmic denominator increment
$O(\sum_{i\le j}\sqrt{T_i})=o(T_j)$, with probability one at each
insertion. Narrowing the range of large digits costs at most
$O(\sum_{i\le j}\log(2i))=o(T_j)$ in log mass. Thus \eqref{cyl}
still holds. Each stopping family has disjoint cylinder interiors
because words at each step have equal length and the insertion
rule depends only on the observed prefix. The counting argument
at radius $\exp(-2T_j)$ gives the packing lower bound as before.

For finite $b$ the two bounds at scales $T_j\le x\le T_j+B_j$
use only \eqref{cyl} and \eqref{sizes}. For
$T_j+B_j\le x\le T_{j+1}$, stop at the first available boundary
after the large digit with log denominator at least $x$, counting
the insertion as one word. If the logarithm after insertion is
still less than $x$, stop there. In both cases $\log q=x+o(x)$.
Indeed the final increment $O(\sqrt{T_{j+1}})$ can affect the
stopping rule only for $x\sim T_{j+1}$. The negative log mass
is at least $2x-S_{j+1}-o(x)$ and the cylinders have length
at least $\exp(-2x-o(x))$. This proves the same Hausdorff bound.
For $b=\infty$ it suffices that the set is nonempty.
The opposite bounds follow from inclusion.
\end{proof}

For $4<p<22/5$ take $v$ from Theorem~\ref{cutoffs}. The choices
$c=0$, $0<c<\infty$ and $c=\infty$ distinguish arbitrarily long
multiplicative intervals of bounded loss, a sequence of bounded
loss without such intervals, and the absence of such a sequence.
Here $c$ specifies an arithmetic lower limit. The constants in
\eqref{norm} do not determine an exact operator norm.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}
\small\raggedright
\bibitem{BW} E. Ba\c{s}ako\u{g}lu and Y. Wang, Well-posedness for the periodic
hyperbolic nonlinear Schr\"odinger equations, arXiv: 2510.03211v1.

\vspace{-0.3cm}

\bibitem{BDH} J. Bourgain and C. Demeter, Decouplings for curves and
hypersurfaces with nonzero Gaussian curvature, J. Anal. Math.
{\bf 133} (2017), 279--311.

\vspace{-0.3cm}

\bibitem{CF} W. Cheng and J. Feng, Irrationality exponents and
partial quotient growth in continued fractions, arXiv: 2609.25812v1.

\vspace{-0.3cm}

\bibitem{DW} C. Demeter and S. Wu, Restriction and decoupling
estimates for the hyperbolic paraboloid in $\R^3$, arXiv: 2505.09037v2.

\vspace{-0.3cm}

\bibitem{Du} J. Du, Parabola decoupling inequalities with constant
loss, arXiv: 2612.14426v1.

\vspace{-0.3cm}

\bibitem{Falconer} K. Falconer, \textit{Fractal Geometry:
Mathematical Foundations and Applications}, third edition,
John Wiley \& Sons, Chichester, 2014.

\vspace{-0.3cm}

\bibitem{FMZ} L. Fang, C.~G. Moreira and Y. Zhang, Fractal
geometry of continued fractions with large coefficients and
dimension drop problems, arXiv: 2409.00521v1.

\vspace{-0.3cm}

\bibitem{GMO} L. Guth, D. Maldague and C. Oh, $\ell^2$ decoupling
theorem for surfaces in $\R^3$, Anal. PDE {\bf 19} (2026), 167--202.

\vspace{-0.3cm}

\bibitem{P355} P. Ivanisvili (curator), Hyperbolic Strichartz on
irrational tori: constants and epsilon-removal, Problem P355,
\href{https://github.com/paatai/bourgain-problems/blob/7ab159ff2d95380948ce912400edf3264cda8139/problems/p355-hyperbolic-strichartz-irrational-tori-constants/problem.pdf}{Bourgain Problems collection},
6 December 2026, updated 29 December 2026.

\vspace{-0.3cm}

\bibitem{Khinchin} A.~Y. Khinchin, \textit{Continued Fractions},
University of Chicago Press, Chicago, 1964.

\vspace{-0.3cm}

\bibitem{KV} R. Killip and M. Vi\c{s}an, Scale invariant Strichartz
estimates on tori and applications, Math. Res. Lett. {\bf 23} (2016), 445--472.

\vspace{-0.3cm}

\bibitem{LSW} R. Liang, S. Shen and Y. Wang, Sharp Strichartz
estimates on quadratic irrational tori, arXiv: 2609.21069v1.

\vspace{-0.3cm}

\bibitem{LZ} B. Liu and X. Zheng, Symmetric hyperbolic
Schr\"odinger equations on tori, arXiv: 2604.00403v1.

\vspace{-0.3cm}

\bibitem{Yang} K. Yang, Long-time Strichartz estimates for
quadratic forms on four-dimensional tori with an application
to the growth of Sobolev norms for the cubic Schr\"odinger equation,
arXiv: 2612.30487v1.
\end{thebibliography}
\end{document}